\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usetikzlibrary{decorations.markings,arrows.meta}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Sph}{\widehat{\mathbb C}}
\newcommand{\Cs}{\mathbb C^{*}}
\title{A happy edge is never redrawn in a shortest redrawing sequence}
\author{Vamshi Jandhyala}
\address{London, United Kingdom. ORCID 0009-0006-6708-5805}
\date{Preprint v1, 12 December 2026; not peer reviewed.}
\begin{document}
\begin{abstract}
Two plane drawings $R$ and $B$ of a graph with the same vertex positions can sometimes be joined by a sequence of
plane drawings in which each step redraws a single edge. Goetze, Sommer and Ueckerdt asked whether an edge that is
drawn identically in $R$ and $B$ is ever redrawn in a shortest such sequence. We show that it never is: any
sequence that redraws such an edge $m$ times can be replaced by one that keeps it fixed, redraws the same other
edges in the same order, and is exactly $m$ steps shorter. The proof unrolls the sphere around the fixed edge.
Every edge with no end at the fixed edge's endpoints winds around them with zero net turning, and one homeomorphism of the
unrolled strip into the sphere slit along the fixed edge then carries the whole sequence across at once, however
many curves cross the fixed edge at the same time. The analytic and combinatorial steps are formalised in Lean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Fix a graph and a position in the plane for each vertex. A plane drawing joins each edge's two endpoints by a simple
curve, so that curves meet only at shared endpoints. Goetze, Sommer and Ueckerdt \cite{GSU} studied how one plane
drawing $R$ can be turned into another plane drawing $B$ when a single step may replace the curve of one edge by
any other curve, provided the drawing stays plane after the step. Such a sequence need not exist, even for a
matching with two edges, and they give a polynomial-time test for when it does. How short a sequence can be is
less clear. They ask whether deciding if $R$ can be reconfigured into $B$ in at most $k$ steps is NP-hard
\cite[Question~4.1]{GSU}, for which He \cite{He} has since posted an NP-hardness proof, and they pose the following
question \cite[Question~4.2]{GSU} (Questions 16 and 17 in the HTML rendering of the same version).

\begin{quote}
\emph{Happy edge property.} Suppose $R(e)=B(e)$ for an edge $e$, and $R=D_0,D_1,\dots,D_L=B$ is a shortest
redrawing sequence. Is $D_i(e)=R(e)$ for every $i$?
\end{quote}

An edge drawn identically in $R$ and $B$ is called \emph{happy}. There is a plausible reason to move one. In
Figure~\ref{fig:setting} the happy edge $e=uv$ sits in the way: the edge $g$ has to travel from its curve in $R$ to
its curve in $B$, and the straightest route for $g$ passes through the segment $e_0=R(e)$. Lifting $e$ out of the
way, moving $g$, and putting $e$ back costs two extra steps, but one could imagine it saving more than two steps
elsewhere when several edges are tangled around $u$ and $v$. For other reconfiguration problems this trade really
happens: for flips of plane spanning trees, common edges must sometimes be flipped
\cite{ADKRV}, and for flip graphs of punctured polygons the corresponding convexity fails \cite{PW}. The answer
here is that the trade never pays, and never even breaks even.

\begin{theorem}\label{thm:main}
Let $R$ and $B$ be plane drawings of a finite graph $G$ with the same vertex positions, and let $e$ be an edge with
$R(e)=B(e)=e_0$. Suppose $R=D_0,\dots,D_L=B$ is a redrawing sequence in which $e$ is redrawn $m$ times. Then there
is a redrawing sequence from $R$ to $B$ of length exactly $L-m$ in which $e$ is drawn as $e_0$ throughout and the
other edges are redrawn in the same order as in the original sequence.
\end{theorem}

\begin{corollary}\label{cor:main}
Every shortest redrawing sequence from $R$ to $B$ leaves every happy edge untouched. More strongly, any redrawing
sequence can be shortened to one that redraws only edges that are not happy, by deleting all its steps on happy
edges and redrawing the remaining edges along new curves.
\end{corollary}

Theorem~\ref{thm:main} answers the question in its strong form: no shortest sequence moves a happy edge, so there
are no ties. Corollary~\ref{cor:main} follows by applying the theorem to the happy edges one at a time
(Section~\ref{sec:proof}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05,
  mid arrow/.style={postaction={decorate},decoration={markings,mark=at position .55 with {\arrow{Stealth}}}}]
\coordinate (u) at (0,0); \coordinate (v) at (4,0);
\draw[very thick] (u) -- node[pos=0.28,below=1pt]{$e_0$} (v);
\fill (u) circle (2pt) node[left]{$u$}; \fill (v) circle (2pt) node[right]{$v$};
\fill (1.5,1.6) circle (2pt) node[above left]{$x$}; \fill (2.6,-1.6) circle (2pt) node[below right]{$y$};
\draw[blue!70!black,thick] (1.5,1.6) .. controls (0.8,0.6) and (-0.9,0.7) .. (-0.9,0) .. controls (-0.9,-0.9) and (1.6,-1.2) .. (2.6,-1.6);
\node[blue!70!black] at (-1.25,0.55) {$R(g)$};
\draw[red!70!black,thick,mid arrow] (1.5,1.6) .. controls (1.8,0.8) and (2.0,0.4) .. (2.1,0) .. controls (2.2,-0.6) and (2.4,-1.0) .. (2.6,-1.6);
\node[red!70!black] at (2.55,0.75) {$c$};
\draw[green!45!black,thick,dashed] (1.5,1.6) .. controls (3.5,1.9) and (5.0,0.9) .. (5.0,0) .. controls (5.0,-1.0) and (3.5,-1.4) .. (2.6,-1.6);
\node[green!45!black] at (5.35,0.6) {$B(g)$};
\draw[orange!80!black,thick] (3.3,0.9) .. controls (3.0,0.4) and (3.1,-0.4) .. (3.4,-0.9) .. controls (3.7,-1.2) and (4.4,-0.6) .. (3.6,-0.2) .. controls (3.4,-0.05) and (3.3,0.4) .. (3.7,0.5);
\node[orange!80!black] at (3.05,1.05) {$c'$};
\end{tikzpicture}
\caption{The happy edge $e=uv$ is drawn as the segment $e_0$ in both $R$ and $B$. The edge $g=xy$ goes round $u$
in $R$ (solid blue) and round $v$ in $B$ (dashed green). The red curve $c$ is the direct route; it crosses the
interior of $e_0$ once, so it can be used only while $e$ is drawn elsewhere. The orange curve $c'$ crosses $e_0$
twice in opposite directions. Lemma~\ref{lem:winding} says every curve that $g$ ever uses crosses $e_0$ with signed
count zero, which $c$ fails, so $c$ can never occur in any redrawing sequence at all.}
\label{fig:setting}
\end{figure}

\subsection*{The idea}
Put $u$ and $v$ at the two poles of the sphere and unroll longitude, so the sphere without its poles becomes an
infinite strip in which $e_0$ appears as the horizontal lines $y\in\mathbb Z$. An edge with no end at $u$ or $v$ can
be redrawn only while the current curve of $e$ separates nothing it needs, and this pins the net turning of the
edge around the poles at zero (Lemma~\ref{lem:winding}). So every such edge lifts to a curve in the strip that starts
and ends in the central band $0<y<1$, although in between it may visit other bands. We then squeeze the whole
strip into the central band by a single homeomorphism that is the identity near every vertex other than $u$ and $v$ and near every arc of the
sequence that already avoids $e_0$ (Figure~\ref{fig:strip}). Because one map is applied to every curve at every time, curves that
were disjoint stay disjoint, and the curves of $R$ and $B$ do not move. Steps on $e$ become repetitions and are
deleted.

A direct local repair (rerouting each curve that crosses $e_0$ around $u$ or $v$) works when one curve at a time
crosses $e_0$, but it runs into trouble when two curves cross $e_0$ at once and must be rerouted around the same
endpoint in a compatible order. The unrolled strip removes this difficulty, since the order in which curves cross
$e_0$ is never examined.

\subsection*{Related work}
For flip graphs of triangulations of surfaces, Disarlo and Parlier \cite{DP} proved that the triangulations containing
a given multiarc form a strongly convex subgraph, so a geodesic between two triangulations never flips an arc they
share; Parlier and Weber \cite{PWeber} proved the analogue for graphs of $k$-multiarcs. Their projection combs arcs
along the common arc into its endpoints, which changes the endpoints of the combed arcs. That is harmless for
unlabelled arcs up to isotopy and unavailable here, where each edge has fixed endpoints and curves are compared as
point sets. Pournin and Wang \cite[Theorem~1.3]{PW} showed that in flip graphs of Euclidean convex polygons with two added punctures or flat
vertices the subgraph of triangulations containing a fixed arc need not even be weakly convex, and Aichholzer,
Dorfer, Kramer, Rieck and Vogtenhuber \cite{ADKRV} showed that the corresponding happy edge conjecture for flips of plane
spanning trees is false.

That some sequence keeps every happy edge fixed already follows from the construction of \cite{GSU}: a happy
edge never crosses a curve of $B$, so their lens switches never redraw it, and their final phase redraws only edges
whose curve still differs from $B$. Their sequence has length at most $|E(G)|+\operatorname{cr}(R,B)$
\cite[Corollary~3.6]{GSU}, which is in general not shortest. What is new here is that an arbitrary sequence, in
particular a shortest one, can be shortened by exactly the number of steps on the happy edge without changing the
order of the other steps.

The invariant behind Lemma~\ref{lem:winding} is known in another form. Ito, Iwamasa, Kakimura, Kobayashi, Maezawa,
Nozaki, Okamoto and Ozeki \cite[Corollary~3.5]{IIKKMNOO} showed that if a linkage $P=(P_1,\dots,P_k)$ of piecewise smooth plane curves with
transverse crossings can be rerouted one curve at a time into a linkage $Q$, then the algebraic intersection number
$\mu(P_i,Q_j)$ is zero for all $i\neq j$. Apply this to the matching formed by $e$ and an edge $g$ with no end at $u$
or $v$, taking the sequence $D_0,\dots,D_i$ restricted to these two edges with repetitions deleted: since $D_i(e)=e_0$,
it gives the zero signed crossing count of Lemma~\ref{lem:winding} under those regularity assumptions. The
$B$-locality of \cite[Corollary~3.3]{GSU}, which builds on the same result, gives it too after abelianising. The lifting argument below needs
none of them and gives the statement in the form the compression uses.

\section{The model}\label{sec:model}

We use the model of \cite{GSU}. Let $G$ be a finite simple graph whose vertices are distinct points of the plane.
An \emph{arc} is a subset of the plane homeomorphic to $[0,1]$; its \emph{interior} excludes its two endpoints. A
\emph{drawing} $D$ assigns to each edge $xy$ an arc $D(xy)$ with endpoints $x$ and $y$ whose interior contains no
vertex. It is \emph{plane} if two arcs of different edges meet only in common endpoints. A \emph{redrawing
sequence} of length $L$ is a list $D_0,\dots,D_L$ of plane drawings in which consecutive drawings differ in the arc
of exactly one edge; the step from $D_{i-1}$ to $D_i$ \emph{redraws} that edge. Goetze, Sommer and Ueckerdt assume
that two distinct curves of two drawings meet in finitely many points and cross at each common interior point. If
this holds for any two distinct arcs occurring anywhere in a sequence, it holds for the sequence we construct
(Lemma~\ref{lem:new}(3),(4)); the rest of the proof never uses it.

All of these notions are preserved by homeomorphisms of the sphere. We work on the Riemann sphere
$\Sph=\mathbb C\cup\{\infty\}$, regarding the plane as $\Sph$ minus a point $\omega$ that no arc meets.

\section{Coordinates and zero net turning}\label{sec:winding}

Fix the happy edge $e=uv$ and $e_0=R(e)=B(e)$. Every arc in the plane is tame: some homeomorphism of the plane
carries it onto a straight segment \cite[Chapter~10]{Moise}. Composing such a homeomorphism with a M\"obius
transformation, we may assume
\[
  u=0,\qquad v=\infty,\qquad e_0=[0,\infty]=\{t\in\mathbb R:t\ge 0\}\cup\{\infty\},
\]
with $\omega$ some point of $\Cs\setminus e_0$. The same theorem shows that the complement in $\Sph$ of any arc is an
open disc, hence simply connected.

Let $\pi\colon\mathbb C\to\Cs$ be the covering map $\pi(x+iy)=e^{x+2\pi i y}$. Its real coordinate $x=\log|z|$
records height between the poles, and $y$ records longitude measured in full turns, with $e_0$ at integer $y$. The
open band $\Sigma=\{x+iy:0<y<1\}$ is mapped homeomorphically onto $\Sph\setminus e_0$; for a point $z$ of
$\Sph\setminus e_0$ write $\hat z$ for its preimage in $\Sigma$.

\begin{lemma}[zero net turning]\label{lem:winding}
Let $g=xy$ be an edge with $x,y\notin\{u,v\}$. For every $i$, the lift through $\pi$ of the arc $D_i(g)$, starting at
$\hat x$, ends at $\hat y$.
\end{lemma}

In words: as $g$ is pushed around during the sequence, it may cross $e_0$ back and forth, but it never acquires a
net turn around $u$ and $v$. Counting each crossing of the interior of $e_0$ as $+1$ or $-1$ according to its
direction, the lemma says the signed count is zero, since that count is the change of the integer part of $y$ along
the lift.

\begin{proof}
The arc $R(g)$ misses $e_0$, because $R$ is plane and $g$ has no end on $e$. So it lies in $\Sph\setminus e_0$, and its lift
from $\hat x$ stays in $\Sigma$ and ends at $\hat y$. The lift of $D_i(g)$ changes only when $g$ is redrawn. Suppose
the step from $D_{i-1}$ to $D_i$ replaces the arc $c$ of $g$ by $d$, and let $E=D_{i-1}(e)=D_i(e)$ be the current arc
of $e$. Neither $c$ nor $d$ meets $E$, because both drawings are plane and $g$ and $e$ share no endpoint. So $c$ and
$d$ lie in the simply connected set $\Sph\setminus E$, which is contained in $\Cs$ because $E$ contains $0$ and
$\infty$. Hence $c$ and $d$ are homotopic in $\Cs$ with their endpoints fixed, and by the homotopy lifting property of
coverings \cite[Proposition~1.30]{Hatcher} their lifts from $\hat x$ have the same endpoint. Induction on $i$ proves
the lemma.
\end{proof}

The homotopy may pass through $\omega$ or through other vertices. This does no harm, since it is used only to
compare endpoints of lifts in $\Cs$.

\section{The compression and the proof}\label{sec:proof}

\subsection*{One lift for every arc}
Call an arc \emph{used} if it is $D_i(g)$ for some $i$ and some edge $g\neq e$. Parametrise each used arc $c$ by
$[0,1]$ from one endpoint $x$, choosing $x\notin\{u,v\}$; this is possible because $G$ is simple, so no edge other
than $e$ joins $u$ to $v$. If neither end of $c$ is a pole, let $\hat c$ be its lift from $\hat x$; by
Lemma~\ref{lem:winding} it ends at $\hat y$. If $c$ ends at a pole, $c([0,1))$ lies in $\Cs$ and we lift it on
$[0,1)$ from $\hat x$, by lifting on each $[0,1-1/n]$; along this lift the height $x=\log|c(s)|$ tends to $-\infty$
or $+\infty$. One lift is chosen for each used arc, once for the whole sequence, depending only on the arc and the edge
that uses it. A used arc whose interior misses $e_0$ lifts into $\Sigma$, since its part in $\Cs$ is connected and
starts in $\Sigma$.

\subsection*{The region to be kept fixed}
Let $K$ be the union of all vertices, the point $\omega$, and all used arcs whose interiors miss $e_0$. It is a finite
union of compact sets, so it is compact; it contains every arc of $R$ and $B$ other than $e_0$, because $R$ and $B$
are plane. Its preimage $K'=\pi^{-1}(K\setminus\{0,\infty\})$ is closed in $\mathbb C$, invariant under $y\mapsto
y+1$, and disjoint from the lines $y\in\mathbb Z$ (those lie over the interior of $e_0$). Put
\[
  b(x)=\min\Bigl\{\tfrac14,\ \tfrac12\operatorname{dist}\bigl(x,\,K'\bigr)\Bigr\}\qquad(x\in\mathbb R),
\]
where $x$ is the point $x+0i$. The distance from a fixed point to a closed set is $1$-Lipschitz and here positive, so
$b$ is continuous with $0<b\le \frac14$. Every point $\hat z=x+iy$ with $z\in K\setminus\{0,\infty\}$ satisfies
$b(x)<y<1-b(x)$: its distance to $x$ is $y$, and $\hat z-i\in K'$ is at distance $1-y$ from $x$.

\subsection*{The compression}
For $0<b\le\frac14$ define $\varphi_b\colon\mathbb R\to(0,1)$ by
\[
  \varphi_b(y)=\begin{cases} \dfrac{b}{1+b-y}, & y<b,\\[1.2ex] y, & b\le y\le 1-b,\\[0.6ex]
  1-\dfrac{b}{y+b}, & y>1-b.\end{cases}
\]
In words: $\varphi_b$ leaves the band $[b,1-b]$ alone and squeezes each of the two half-lines beyond it into a
thin layer of width $b$ next to the edge of the strip. The three pieces agree at $y=b$ and $y=1-b$, each is
strictly increasing, and the outer pieces tend to $0$ and $1$ at $-\infty$ and $+\infty$. So $\varphi_b$ is an
increasing bijection of $\mathbb R$ onto $(0,1)$. Its inverse is given by the explicit formulas $1+b-b/w$,
$w$ and $b/(1-w)-b$ on the three pieces, so $(b,w)\mapsto\varphi_b^{-1}(w)$ is continuous, as is
$(b,y)\mapsto\varphi_b(y)$. Hence
\[
  F(x+iy)=\pi\bigl(x+i\,\varphi_{b(x)}(y)\bigr)
\]
is a homeomorphism of $\mathbb C$ onto $\Sph\setminus e_0$. It preserves the modulus, $|F(w)|=|\pi(w)|$, and
$F(\hat z)=z$ for every $z\in K\setminus\{0,\infty\}$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.86,every node/.style={font=\small}]
\begin{scope}
\foreach \k in {-1,0,1,2} {\draw[gray] (-0.2,\k) -- (5.2,\k);}
\node[gray,left] at (-0.2,0) {$y=0$}; \node[gray,left] at (-0.2,1) {$y=1$};
\node[gray,left] at (-0.2,2) {$y=2$}; \node[gray,left] at (-0.2,-1) {$y=-1$};
\fill[blue!8] (-0.2,0.15) rectangle (5.2,0.85);
\fill (0.6,0.5) circle (1.6pt) node[above]{$\hat x$};
\fill (4.4,0.55) circle (1.6pt) node[above]{$\hat y$};
\draw[red!70!black,thick] (0.6,0.5) .. controls (1.2,1.6) and (2.0,2.4) .. (2.6,1.8) .. controls (3.2,1.2) and (3.6,-0.6) .. (4.0,-0.4) .. controls (4.3,-0.2) and (4.3,0.3) .. (4.4,0.55);
\node[red!70!black] at (2.6,2.25) {$\hat c$};
\node at (2.5,-1.55) {(a) a lift in the strip};
\end{scope}
\begin{scope}[xshift=6.8cm]
\foreach \k in {0,1} {\draw[very thick] (-0.2,\k) -- (5.2,\k);}
\node[left] at (-0.2,0) {$e_0$}; \node[left] at (-0.2,1) {$e_0$};
\fill[blue!8] (-0.2,0.15) rectangle (5.2,0.85);
\fill (0.6,0.5) circle (1.6pt) node[above]{$x$};
\fill (4.4,0.55) circle (1.6pt) node[above]{$y$};
\draw[red!70!black,thick] (0.6,0.5) .. controls (1.1,0.9) and (1.9,0.97) .. (2.6,0.95) .. controls (3.2,0.92) and (3.4,0.1) .. (3.8,0.06) .. controls (4.2,0.04) and (4.3,0.3) .. (4.4,0.55);
\node[red!70!black] at (2.6,1.25) {$F(\hat c)$};
\node at (2.5,-1.55) {(b) after the compression $F$};
\end{scope}
\end{tikzpicture}
\caption{(a) In the unrolled coordinates the lines $y\in\mathbb Z$ lie over $e_0$. A curve of $g$ that crosses
$e_0$ leaves the central band and later returns; by Lemma~\ref{lem:winding} both ends lie in the central band. (b)
The compression $F$ is the identity on the shaded band, which contains every vertex other than $u$ and $v$ and every arc of the sequence that avoids
$e_0$, and squeezes everything above or below it into a thin layer along the two sides of the slit. The curve
$F(\hat c)$ no longer meets $e_0$.}
\label{fig:strip}
\end{figure}

\subsection*{The new arcs}
For a used arc $c$ let $N(c)$ be $F(\hat c)$ together with the pole endpoints of $c$, if any.

\begin{lemma}\label{lem:new}
For used arcs $c$ and $d$:
\begin{enumerate}
\item $N(c)$ is an arc with the same endpoints as $c$, its interior misses $e_0$, every vertex and $\omega$;
\item if the interiors of $c$ and $e_0$ are disjoint, then $N(c)=c$;
\item each point of $N(c)\cap N(d)$ other than $0$ and $\infty$ has the form
$F(\hat c(s))=F(\hat d(t))$ with $c(s)=d(t)$; distinct such points give distinct points of $c\cap d$, and the compressed point $F(\hat c(s))=F(\hat d(t))$ is a crossing of
$N(c)$ and $N(d)$ whenever $c(s)=d(t)$ is a crossing of $c$ and $d$;
\item if $N(c)=N(d)$ then $c=d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The non-pole endpoints are correct because the lifts start and end at $\hat x$ and $\hat y$ and $F(\hat x)=x$.
At a pole endpoint, $|F(\hat c(s))|=|c(s)|$ tends to $0$ or $\infty$, so adding the pole gives a continuous
parametrisation. The lift $\hat c$ is injective because $\pi\circ\hat c=c$ is, and $F$ is injective, so $N(c)$ is a
simple arc. Its interior lies in $F(\mathbb C)=\Sph\setminus e_0$. If $F(\hat c(s))=z$ for a vertex $z\notin\{0,\infty\}$
or $z=\omega$, then $\hat c(s)=\hat z$ because $F$ is injective and $F(\hat z)=z$, so $c(s)=z$, which is impossible
for an interior point $s$.

(2) In this case $\hat c\subset\Sigma$ consists of the points $\hat z$ with $z$ in $c\subset K$, and $F(\hat z)=z$.

(3) Injectivity of $F$ gives $\hat c(s)=\hat d(t)$, and applying $\pi$ gives $c(s)=d(t)$. Two distinct points of
$N(c)$ have distinct parameters $s$, hence distinct images $c(s)$. Near a common point, $\pi$ has a local inverse
$\sigma$ on a neighbourhood of $c(s)$ taking $c(s)$ to $\hat c(s)$; there $N(c)=(F\circ\sigma)(c)$ and
$N(d)=(F\circ\sigma)(d)$ for one and the same local homeomorphism $F\circ\sigma$, which preserves crossing.

(4) On the parameters that do not map to poles, $c=\pi\circ F^{-1}\circ N(c)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Define drawings $Q_0,\dots,Q_L$ by $Q_i(e)=e_0$ and $Q_i(g)=N(D_i(g))$ for $g\neq e$. Each $Q_i$ is plane. Two arcs
$Q_i(g)$ and $Q_i(h)$ with $g,h\neq e$ can meet only at $0$ or $\infty$, which by Lemma~\ref{lem:new}(1) happens
only at a shared endpoint, or at a point coming from a common point of $D_i(g)$ and $D_i(h)$ by
Lemma~\ref{lem:new}(3), which is a shared endpoint because $D_i$ is plane. An arc $Q_i(g)$ meets $e_0$ only at the
endpoints of $g$ that are poles, and such endpoints are shared with $e$. By Lemma~\ref{lem:new}(3) and (4), distinct arcs of
the new sequence meet in finitely many points and cross at each common interior point; arcs of the form $N(c)$
meet $e_0$ only in poles.

By Lemma~\ref{lem:new}(2), $Q_0=R$ and $Q_L=B$. If the step from $D_{i-1}$ to $D_i$ redraws an edge $g\neq e$, then
$Q_{i-1}$ and $Q_i$ differ exactly in the arc of $g$, by Lemma~\ref{lem:new}(4). If it redraws $e$, then
$Q_{i-1}=Q_i$. Deleting these $m$ repetitions leaves a redrawing sequence of length $L-m$ from $R$ to $B$ that keeps
$e$ at $e_0$ and redraws the other edges in the original order.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
If a shortest sequence redrew a happy edge, Theorem~\ref{thm:main} would give a strictly shorter one. For the second
statement, apply the theorem to the happy edges $e^{(1)},\dots,e^{(k)}$ in turn. After the $j$-th application,
$e^{(1)},\dots,e^{(j)}$ are fixed throughout. Their fixed arcs meet the arc of $e^{(j+1)}$ only at shared endpoints,
because $R$ is plane, so they belong to the set $K$ of the next application and stay fixed by
Lemma~\ref{lem:new}(2). Each application deletes exactly the steps on its edge.
\end{proof}

\begin{remark}
The construction never uses the degrees of $u$ and $v$ or the number of curves crossing $e_0$ at any moment. The only
global input is Lemma~\ref{lem:winding}, which is where planarity of the intermediate drawings enters: an edge can
be redrawn only while the current arc of $e$ is present, and that arc connects the two poles.
\end{remark}

\section*{Formalisation, verification and AI use}

The Lean~4 files accompanying this paper (Mathlib, standard axioms only) prove the properties of $\varphi_b$ used in
Section~\ref{sec:proof} (continuity in $(b,y)$, strict monotonicity, range $(0,1)$, the identity on $[b,1-b]$,
the explicit inverse), the endpoint statement behind Lemma~\ref{lem:winding} for any covering map and any simply
connected subset of the base, the pointwise pull-back of common points through the injective map $F$ used in Lemma~\ref{lem:new}(3) and (4), and the step count
$L-m$ in the proof of Theorem~\ref{thm:main}. The tameness of plane arcs \cite{Moise}, the reduction to the
coordinates of Section~\ref{sec:winding}, and the behaviour of lifts at the poles are cited or argued in the text
and are not formalised. The file \texttt{lean/README.md} lists each statement with its Lean name; the passage from these pointwise
statements to the set-level ones of Lemma~\ref{lem:new} is argued in the text.

The proof of Theorem~\ref{thm:main} was found by Codex (OpenAI, model gpt-6.3-astra), working from a summary of
earlier partial results that are now subsumed. Claude Opus 5.5 (Anthropic) checked that proof step by step, wrote
this paper in its present form, and wrote the Lean formalisation. Codex also refereed the paper. The author
directed the work.

\section*{Data availability}
The Lean files and the source of this paper are in the Zenodo record doi:10.5281/zenodo.25134716 and in the
folder \texttt{happy-edge-redrawing} (tag \texttt{happy-edge-redrawing-v1}) of the repository\\
\url{https://github.com/jvvk/mathematics}.

\end{document}